\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=0.89in,vmargin=0.76in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Uniform boundary comparison in the planar Gaussian spin glass},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, boundary conditions, Hilbert projective metric, link overlap}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\pr}{\mathbb P}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\mi}{\mathsf I}
\newcommand{\en}{\mathsf H}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Uniform boundary comparison\\in the planar Gaussian spin glass}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25135590}}
\begin{document}
\maketitle
\begin{abstract}
In the planar Edwards--Anderson model with independent standard Gaussian couplings and zero field, fix any positive finite temperature. Consider an event in a square of side $L$ and impose boundary conditions on the concentric square of side $3L$. We prove that the expected maximum change of the log probability of the event is $o(L)$, even when the event and both boundary conditions are chosen after seeing all the couplings. Equivalently, the expected Hilbert projective diameter of the annular transfer matrix is sublinear in the perimeter. We switch two samples using sign patterns with few changes. Two random intermediate squares let us apply Gaussian concentration despite the choice of the original boundaries. The estimate controls the cost of changing the boundary even for events exponentially rare in $L$. We apply it to the probability that the link overlaps of one free sample with two others differ by a fixed amount.
\end{abstract}

\section{A uniform comparison}

A direct bound on the effect of changing the boundary charges every bond entering the box. In two dimensions this costs order $L$. We show that if the event of interest is separated from that boundary by a distance of order $L$, even the worst change in its log probability costs less to first order. The event can be as rare as the occurrence of one prescribed configuration.

Write $Q_L$ for a square of $L$ by $L$ sites of $\Z^2$, and $Q_{3L}$ for its enlargement by $L$ layers on each side. The rim consists of the sites with a neighbor outside. Take spins in $\{-1,1\}$, nearest-neighbor edges $e=xy$, fixed $0<\beta<\infty$, and weight
\[
 \exp\Big(\beta\sum_{e=xy}J_e\sigma_x\sigma_y\Big).
\]
On the closed annulus between the two rims include all its edges, including those along both rims. Let $M(a,b)$ be the sum of weights with inner spins fixed to $a$ on the inner rim and outer spins fixed to $b$ on the outer rim. All entries are positive.

\begin{theorem}\label{main}
For iid standard Gaussian couplings,
\[
 D_L=\max_{a,a',b,b'}\log\frac{M(a,b)M(a',b')}{M(a,b')M(a',b)},
 \qquad \E D_L=o(L).
\]
\end{theorem}

This maximum is the Hilbert projective diameter of the positive matrix $M$ \cite[Theorems 2--3]{GHT}. To see its meaning here, replace each of the four assignments by an arbitrary nonnegative nonzero weight on the corresponding rim. For example $M(v,w)=\sum_{a,b}v(a)M(a,b)w(b)$. The absolute log cross ratio is still at most $D_L$ by multiplication and summation. Let $v_A$ and $v_*$ be the interior sums with and without the event $A$ imposed in $Q_L$, omitting rim edges already counted. Then $\pi_w(A)=M(v_A,w)/M(v_*,w)$. Point masses give fixed boundary conditions and constant weights give free boundary. For every nonempty event $A$ and any two outer weights $w,w'$ this gives
\begin{equation}\label{prob}
 \big|\log\pi_w(A)-\log\pi_{w'}(A)\big|\le D_L,
\end{equation}
where $\pi_w$ is the law on $Q_{3L}$ weighted by $w$ on its rim. The same bound holds for positive expectations of nonnegative functions on the core. Taking the event that the inner rim equals $a$ and then $a'$ bounds $D_L$ by twice the largest change in \eqref{prob}. These statements allow all choices to depend on $J$. The estimate gives no vanishing bound on total variation. Its scale matters for the last section. An exponential upper estimate for a difference of overlaps in a free box would rule out variation of bond means within a sampled state. The comparison lets one ask for that estimate without conditioning the samples on a common thermal rim.

\paragraph{Earlier bounds.}
For a fixed reversal of coupling signs along a seam, the Gaussian estimate of Wang, Zhu and Chueng \cite[Theorem 3]{WZC} gives an exponentially small tail at perimeter scale. The rate in that bound at threshold $\epsilon L$ is too small for a union over the exponentially many assignments of spins to the rims when $\epsilon$ is small. Dario, Harel and Peled \cite[Theorem 2]{DHP} allow disorder-dependent boundaries in estimates on spatially averaged observables against deterministic weights. Here the quantity is a log ratio at the smaller surface scale. The stationary information bound of \cite[Theorem 1]{planar} concerns a thermal average. We will use it on short pieces of intermediate rims, after taking a local limit. This is where the proof recovers control over the original, unrestricted pins.

\section{Switching across an annulus}

Allow any two concentric square rims $A,B$, inner and outer respectively, with both side lengths and their difference between $cL$ and $CL$ for fixed $0<c<C$. Use $N$ for their matrix. Write $G_k$ for the sign strings on $B$ with at most $k$ changes in cyclic order. Multiplication of strings is pointwise.

\begin{lemma}\label{switch}
For real stationary couplings there is a deterministic $k=o(L)$ such that with probability tending to one, simultaneously for every four pins,
\begin{equation}\label{mask}
 N(a,b)N(a',b')\le 2\sum_{g\in G_k}N(a,gb')N(a',gb).
\end{equation}
The error probability is uniform over the indicated choices of shape.
\end{lemma}
\begin{proof}
Take two independent samples at the specified pairs of pins. Color vertices by the product $\rho$ of the two spins. List, in cyclic order, the vertices of $B$ joined to $A$ by a path in their own color. Let $K$ be the number of changes of color in this list, zero for an empty list.

If $K\ge4$, select one vertex per run. These vertices are in distinct monochromatic components. Indeed if two of the same color were connected, a simple path joining them with short outward tails to a slightly larger square would cut off a disk missing $A$. Both complementary outer arcs contain a selected point of the opposite color. The one on the disk side could not reach $A$. Here the tails at all selected points can be taken disjoint and in their original cyclic order. Thus there are $K$ disjoint crossings of alternating colors.

We claim for every $\epsilon>0$ that
\[
 \E\max_{a,a',b,b'}\pr(K\ge\epsilon L\mid J,\text{pins})\longrightarrow0 .
\]
Otherwise take a sequence of shapes and measurable maximizing pins witnessing failure. Each of the order $L$ concentric contours in the middle third meets all the crossings. Their first hits from $B$ have the same cyclic order by planarity of the disjoint prefixes. Since each perimeter has length $O(L)$, on the event in question at least $c_1\epsilon L$ triples of successive hits of colors $+,-,+$ have both plus sites within distance $C_1/\epsilon$ of each other along the contour. Indeed the sum of the lengths of these two-gap arcs is at most the perimeter.

Root the disorder and samples at an independent uniform site of the middle band, extending spins arbitrarily outside the annulus. Subsequential local limits exist by stationarity of the disorder and compactness of the spins. They are stationary since the band has boundary $O(L)$ and area of order $L^2$. They obey the product Gibbs specification for the pair. The finite conditional identities hold away from the pins even for the maximizing rule, since $J$ fixes the pins. Pass to the limit against bounded continuous local tests using continuity of the kernels. Thus the plus sites have finite energy. The Burton--Keane uniqueness theorem \cite{BK}, in the form of \cite[Theorem 7.9]{LP}, gives at most one infinite plus component.

Yet with probability bounded below, the root is the first site of one of the short triples. For every fixed large radius $R$, the root and some site within $C_1/\epsilon$ are then plus sites reaching the boundary of the root's $R$-ball inside the ball, without a connection to each other there. These finite events pass to the limit. Letting $R$ grow gives two distinct infinite components with positive probability, since there are only finitely many possible second sites. This proves the claim.

By diagonalization and Markov's inequality choose $k=o(L)$ so that outside an exceptional set of disorder of probability tending to zero $K\le k$ has probability at least $1/2$ under every pair of pinned laws. On this event take $g=\rho$ on the list and fill each gap with the preceding sign, using constant plus for the empty list. A component meeting $B$ but missing $A$ has all its contacts in a single gap if the list is nonempty. Otherwise the same disk argument separates a listed contact from $A$.

Use the two-spin flip of \cite[Sec.~2.1]{H}. Multiply both samples by $g\rho$ on $B$, extending constantly on each color component meeting $B$ and using multiplier one elsewhere. The gap property makes this consistent and $A$ is unchanged. Energies on same-color edges are preserved and the two contributions cancel on opposite-color edges. The colors are unchanged, so this is reversible. The new outer pins are $gb',gb$. Summing weights proves \eqref{mask}.
\end{proof}

For example, normalize the rows of $N$ to probabilities $P_a$. Fix $a'$ in \eqref{mask} and sum over $b'$. Since each multiplication by $g$ permutes the columns,
\[
 \sum_b\max_a P_a(b)\le 2|G_k|
\]
on the good event. Binomial counting gives $\log |G_k|=o(L)$. The logarithm of the left side, the maximal leakage for any full-support input \cite[Theorem 1]{IWK}, is always at most $|B|\log2$, so its expectation is $o(L)$. This argument uses free output weights.

\section{A seam with little information}

Return to iid standard Gaussian disorder. We allow the two side lengths to depend on an auxiliary finite random variable $H$ independent of $J$, within the same bounds as before. Choose $r=r_L\to\infty$ with $(k+1)r=o(L)$. Let $F$ be the edges joining the square $r$ layers inward from $B$ to the next layer out. Conditioning on $H,J_{F^c}$ includes all the disorder off this seam. Use natural logarithms throughout.

\begin{lemma}\label{seam}
Let $W=(v,v',w,w')$ be four random finite nonnegative nonzero rim weights, the first two on $A$ and the others on $B$. If $\mi(W;J_F\mid H,J_{F^c})=o(L)$, then
\[
 \log\frac{N(v,w)N(v',w')}{N(v,w')N(v',w)}=o_{\pr}(L).
\]
\end{lemma}

\begin{proof}
For $g\in G_k$ put $w^g(b)=w(gb)$. Changing $w$ to $w^g$ amounts to reversing the signs of certain couplings. To see this, extend $g$ through the outer $r$ layers and put plus inside the seam. On each successive square copy the signs at the perpendicular feet on $B$ from the corresponding sides, resolving corner ties consistently. Each layer has at most $k+4$ changes. Between successive layers away from $F$, signs on normal edges agree except at a bounded number of edges near corners. Flipping the spins by this extension changes signs on a subset of $F$ and on $O((k+1)r)$ further edges. Uniformly over the $\exp(o(L))$ deterministic choices at each shape, the sum of absolute couplings on those further edges is $o_{\pr}(L)$ by an exponential moment and a union bound. Their effect on $\log N$ is at most $2\beta$ times that sum.

For the flips on $F$ first work under the law that preserves $(H,J_{F^c},W)$ and resamples the seam independently. Conditional on the preserved data, the log partition difference for a given flip has mean zero by sign symmetry. Its Lipschitz constant is at most $2\beta\sqrt{|F|}$ since spin products have modulus one. This is the fixed-seam argument of \cite[Theorem 3]{WZC} with arbitrary fixed rim weights. Gaussian concentration and a union bound over the patterns and four pairings give probability at most $\exp(-c_\epsilon L)$ for any difference to exceed $\epsilon L$ in absolute value, at large $L$.

The relative entropy of the true joint law against the resampled law is the information in the hypothesis. Hence this exceptional event has probability $o(1)$ under the true law, by the binary relative entropy bound $p\log(1/q)\le D+\log2$ for event probabilities $p,q$ and relative entropy $D$. Thus $\log N(v,w^g)-\log N(v,w)=o_{\pr}(L)$ uniformly in $g$, and likewise for the other pairings. Summing \eqref{mask} against the four weights bounds the numerator by
\[
 2\sum_{g\in G_k}N(v,(w')^g)N(v',w^g).
\]
The number of terms costs $o(L)$ in the logarithm. Interchanging $w,w'$ gives the other direction.
\end{proof}

\section{Random intermediate rims}

Fix four original pins $a,a',b,b'$ as arbitrary measurable functions of $J$. Given $J$, sample two configurations independently on the original annulus with boundaries $(a,b),(a',b')$. Independently choose intermediate rims $A,B$ with side lengths sampled uniformly from the integers of the same parity as $L$ in $[1.3L,1.5L]$ and $[2.3L,2.5L]$, respectively, with independent choices. Let $H$ give their lengths and use $F$ from Lemma~\ref{seam} for these rims. Write $W$ for the four intermediate spin strings, two per rim.

\begin{lemma}\label{info}
Even for these disorder-dependent original pins,
\[
 \mi(W;J_F\mid H,J_{F^c})=o(L).
\]
\end{lemma}
\begin{proof}
We compare the entropies of $W$ given $(H,J_{F^c})$ and given $(H,J)$. The first can be bounded above from local observations alone. For the second, a lower bound uses the Gibbs specification on a neighborhood of a short straight segment. The key point is that these two estimates use the same local limit.

Divide the rims into straight runs, assigning each corner to one side. For each run in each sample form a rooted law as follows. Sum over sites of that run, translating the disorder and sample to put the site at the origin, average over all randomness and divide by the expected run length. Extend spins arbitrarily outside the original annulus. Pass to a common subsequence of local convergence for the finitely many choices, possible by tightness. Each limit has the original disorder law and is stationary. In fact the possible root sites on each side sweep out a trapezoidal lattice region of area of order $L^2$ with boundary $O(L)$ and equal weights up to corner conventions. Every limit satisfies the Gibbs specification by the same local test as in Lemma~\ref{switch}.

Fix one such choice. In its stationary limit let $h$ be the entropy rate given the full disorder along the corresponding line. That is, for a straight block $B_m$ of $m$ sites along the line, $\en(S_{B_m}\mid J)=mh+o(m)$ by subadditivity. In the following bounds the contribution of this run to the chain rule for entropy is divided by its expected length.

\paragraph{Upper bound.}
In $\en(W\mid H,J_{F^c})$, drop conditioning on the other runs and sample. Divide this run into consecutive blocks of $m$ sites and average over all $m$ offsets. Remainders cost at most $2m\log2$. For each block keep only the couplings within a fixed distance $R$ of it. These miss $F$ for large $L$ since $r\to\infty$. Each possible full block start has weight $1/m$ in the offset average. Mixing over the roots and lengths can only increase conditional entropy. Thus the limiting upper bound is the $m$-block entropy given the local couplings in the rooted limit, divided by $m$. To justify this passage, first keep only finite partitions of those couplings into continuity sets, then refine. End effects disappear for fixed $R,m$. Send $R$ and then $m$ to infinity, using martingale convergence for the finite spin alphabet, to obtain $h$.

\paragraph{Lower bound.}
In $\en(W\mid H,J)$ the samples are independent. Order the runs in one sample arbitrarily and use the chain rule within each run from one end, again averaging over offsets. For a full block farther than $4m$ from both corners, condition additionally on all spins $O$ outside the square of max-norm radius $2m$ about its first site. For large $L$ all other runs are outside this square. Previously revealed sites on this run inside the square form the straight past $P$ of length $2m$. The conditional block entropy is now an expectation of a bounded continuous local function. Indeed the finite Gibbs law inside the square with $P$ fixed uses only the exterior neighbors and local couplings. Dropping contributions near the corners by nonnegativity, the same offset and rooting convention gives a limiting lower bound
\[
 m^{-1}\en(S_{B_m}\mid J,S_P,O)
\]
in the stationary limit. Here $O$ refers to spins in that limit.

Subtracting straight-run entropies of lengths $3m$ and $2m$ gives $\en(S_{B_m}\mid J,S_P)=mh+o(m)$. The loss on adding $O$ is at most $\mi(S_{B_m\cup P};O\mid J)$. To bound it we use the rectangular version of the separated-information estimate \cite[Lemma 3 and proof of Theorem 1]{planar}. In a stationary sample with integrable couplings the information given $J$ between an inner rectangle and the rim of an outer rectangle is $o(m)$ if the side lengths and all four gaps are of order $m$. Indeed the switching bound there is $2\log 2+4\beta\E C_m$ for the least cost $C_m$ of cutting one overlap color across a band strictly inside the gap, and the rectangular cut estimate gives $\E C_m=o(m)$. The Gibbs property allows the whole exterior to be included.

Discard the $\lceil\epsilon m\rceil$ sites of $P$ nearest the back wall, at information cost at most $\lceil\epsilon m\rceil\log2$. The entire remaining segment is at least $\epsilon m$ from $O$ for fixed $0<\epsilon<1$. Take its bounding rectangle and pad by $\lfloor\epsilon m/4\rfloor$ on every side, then pad once more by the same amount for the outer rectangle. At fixed $\epsilon$ both rectangles have side lengths of order $m$ and the outer one misses $O$. Hence the information between the remaining segment and $O$ given $J$ is $o(m)$. Let $\epsilon$ decrease to obtain the claimed loss estimate and the lower bound $h$.

The upper and lower bounds agree for every run. Multiplying by the respective expected lengths, summing and subtracting proves the lemma on every convergent subsequence, and hence in general.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Choose measurable maximizing pins. Denote the intermediate strings by $c,c'$ on $A$ and $e,e'$ on $B$. By Lemmas~\ref{seam} and~\ref{info} applied to their point masses,
\[
 R=\frac{N(c,e')N(c',e)}{N(c,e)N(c',e')},\qquad
 \log R=o_{\pr}(L).
\]
On the other hand $\E[R\mid J,H]=\exp(-D_L)$ exactly. Factor each partition sum into inner, middle and outer pieces with both intermediate rim edge sets assigned to the middle piece only. Multiplication by $R$ cancels both middle factors and substitutes the crossed ones. Exchanging the two outer strings and their outer pieces gives the two full sums with outer pins interchanged.

For every $\epsilon>0$, with disorder probability tending to one the conditional probability given $J$ that $R\ge e^{-\epsilon L}$ is at least $1/2$. This bounds $D_L$ by $\epsilon L+\log2$ there. For uniform integrability compare outer assignments directly. The outer rim energies cancel in the cross ratio, leaving the bound $4\beta\sum |J_e|$ on $D_L$, summed over edges from that rim into the annulus. Divided by $L$, this is bounded in $L^2$.
\end{proof}

\section{An overlap test with free boundary}

Use the stationary experiment of \cite[Theorem 4]{planar}. Given $J$, take a Gibbs state $\Gamma$ from a translation-covariant kernel transported under each finite coupling change $s$ by reweighting with $\exp(\beta s\cdot X)$ and normalizing, where $X_{xy}=S_x S_y$. Draw $S$ from $\Gamma$, with $(J,S)$ stationary and ergodic. Let $\mathcal T$ be the intersection of the completed fields generated by $J$ and spins outside increasing boxes. Restrict vectors to the $n=2L(L-1)$ internal edges of $Q_L$ and put
\[
 q=n^{-1}\E|\Gamma X|^2,\qquad q_*=n^{-1}\E|\E[X\mid\mathcal T]|^2,\qquad
 \Delta=2(q_*-q).
\]
Both orientations occur equally often. The two numbers are independent of $L$ and $\Delta$ measures the variation of bond means in the tail decomposition within the sampled state \cite{level}.

\begin{corollary}
Let $\pi_f$ denote the free law in $Q_{3L}$ at the given couplings. For three independent draws write $Q_{ij}=X_i\cdot X_j/n$ on the core. If $0<d<\Delta/2$, then for every $\eta>0$,
\[
 \pr\big\{\pi_f^{\otimes3}(Q_{12}-Q_{13}\ge d)\ge e^{-\eta L}\big\}\longrightarrow1 .
\]
\end{corollary}
\begin{proof}
Choose $\epsilon>0$ with $q_*-q-2\epsilon>d$. First pin all three draws to the same rim $U$ of $Q_{3L}$ sampled from $S$. Given $J,U$ the first draw can be $S$ itself by the Gibbs property. Write $\pi_U$ for this pinned law. By \cite[Theorem 4 and its proof]{planar}, with probability tending to one over $J,U,X_1$, the conditional chance of $Q_{13}\le q+\epsilon$ is at least $e^{-\eta L/3}$, and $X_1\cdot\pi_U X/n$ converges in probability to $q_*$. Since $Q_{12}\le1$, the latter gives a fixed positive lower bound on the conditional chance of $Q_{12}\ge q_*-\epsilon$ with probability tending to one. Multiply these probabilities by conditional independence. With disorder probability tending to one there exists a rim $U$ for which at least half the first draws satisfy both bounds. Thus the pinned triple probability is at least a positive constant times $e^{-\eta L/3}$. Apply \eqref{prob} to point masses on core configurations and multiply the three comparisons. The cost is at most $3D_L=o_{\pr}(L)$ in the logarithm.
\end{proof}

An exponential upper bound on this free probability along a subsequence, on a fixed positive fraction of disorders, for arbitrarily small fixed $d>0$ would therefore force $\Delta=0$. Such an upper bound and absence of spin-glass order remain open here.

\end{document}